\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,needspace}
\usepackage{xcolor,tikz}
\usetikzlibrary{calc,arrows.meta}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}

\hypersetup{pdftitle={The sharp local planar centering gap},pdfauthor={Robert Barritz}}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}
\numberwithin{equation}{section}
\PaperTitle{The sharp local planar centering gap}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{6 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
For an origin-symmetric planar convex body $K$, let $V(K)$ be its vertex
index and let $W(K)$ restrict the enclosing polygons to genuine
origin-centered quadrilaterals. We determine the sharp asymptotic coefficient
of their difference near the affine-regular hexagon $H$:
\[
\lim_{r\downarrow0}\sup_{0<d_{\mathrm{BM}}(K,H)-1\le r}
\frac{W(K)-V(K)}{(d_{\mathrm{BM}}(K,H)-1)^2}
=\frac{4+3\sqrt2}{32}.
\]
The result is conditional on the stated earlier hexagon minimum, pentagon
bound and complete equality classification. The upper bound covers arbitrary
origin-symmetric convex bodies, including curved boundaries and multiscale
approaches. An exact convex-duality certificate produces a containing
centered quadrilateral; a quadratic cancellation and retained nonnegative
excesses turn its comparison with an actual unrestricted minimum into sharp
metric inequalities. Genuine twelve-gons approach the coefficient in an
iterated limit. No effective radius or complete extremizer classification
is asserted.
\end{abstract}
\PaperAssuranceStatus{The main result is a provisional candidate theorem,
conditional on two earlier hexagon results stated explicitly in the article.
A written proof, adversarial AI component and manuscript reviews, and selected exact
calculations support the argument. The calculations do not mechanically
verify its continuous steps or the imported premises. Further qualified
human or appropriate mechanical examination of the load-bearing arguments
is needed before treating the result as established. No qualified human
mathematical examination or formal proof verification is documented.}
\section{Introduction}

For an origin-symmetric planar convex body, allowing an enclosing polygon
to move away from the origin can reduce the sum of its vertex gauges.
The difference between the unrestricted vertex index and the minimum
over origin-centered quadrilaterals will be called the \emph{centering
gap}. We determine its sharp local quadratic coefficient at the
affine-regular hexagon, conditional on two explicit facts about the
hexagon's exact minimum and equality family.

Write $V(K)$ for the unrestricted index, $W(K)$ for its centered
quadrilateral counterpart, and $\delta(K)=d_{\mathrm{BM}}(K,H)-1$ for
untranslated linear Banach--Mazur distance from
$H=\operatorname{conv}\{\pm e_1,\pm e_2,\pm(1,1)\}$. The proposed
coefficient is
\[
 \frac{4+3\sqrt2}{32}=0.25758252147247766\ldots.
\]
The upper assertion applies to every origin-symmetric planar convex
body near $H$, with no restriction on its face count, smoothness, or
relative perturbation scales. A two-parameter family of genuine
twelve-gons approaches the same coefficient.

The main difficulty is preserving second-order information when the
body has arbitrary or changing contacts. A generic quadratic repair of
a selected centered polygon proves a quadratic bound, but loses the
sharp coefficient. We instead solve a full-body convex problem for
one vertex of a centered quadrilateral. Its exact dual certificate
uses two actual contacts and one actual polar form. The same certificate
gives lower bounds for the two unrestricted vertices. Their comparison
has an unexpected cancellation: different radial boundary points make
no contribution through second order. Retaining the nonnegative losses
then shows that every relevant contact residual is itself second order.
Those residual bounds supply inequalities for actual points and actual
enclosing sides in the intrinsic metric. A scalar square completes
the upper estimate.

Sharpness uses an additional pair near the diagonal hexagon vertex.
It supplies exact inner metric containment while preserving a strict,
cheaper radial cusp at another nearby vertex. This separates the role
of the radial contact from the role of the intrinsic inner vertex.
The lower proof must identify the actual global centered minimum:
the two other limiting centered orientations have strictly larger
first-order lower bounds. A feasible offcenter polygon then gives the
required one-sided estimate for $V$.

Bezdek and Litvak introduced the vertex index and proved the planar
bounds $4\le V(K)\le6$~\cite[Theorem~4.1(ii)]{BL}. The corrected
hexagon minimum and its complete equality classification are the
conditional project inputs stated below~\cite{Hexagon,Equality}.
The first-order, quadratic, and intrinsic octagon analyses developed
the localization and radial-sum methods used here~\cite{NoLinear,Intrinsic}.
The sharp octagonal coefficient is $9/64$ under its stated premises;
the decagon construction of~\cite{Decagon} gives a larger one-sided
limiting quotient. The all-body result~\cite{AllBody} proves an
existential local quadratic law. We reuse its elementary localization,
coercivity, and exposure arguments, with proofs included here. The
new ingredients are the exact convex certificate, the complete
mixed-radial cancellation, its conversion into actual metric rows,
and a matching twelve-gon construction. No earlier perturbative
quadratic conclusion is assumed.

The two limit arguments have different orders. For the upper bound we
take an arbitrary sequence of bodies whose intrinsic distance tends to
zero. For sharpness we first fix a positive direction parameter $\eta$,
let the deformation parameter $e$ tend to zero, and only afterward let
$\eta$ tend to zero. No effective cutoff uniform in $e/\eta$ is claimed.
The intended reader is familiar with gauges, polar and support
functions, compactness, planar determinants, and finite-dimensional
convex duality.

\section{Definitions, hypotheses, and the sharp coefficient}
\label{sec:statement}

A convex body is compact, convex, and has nonempty interior. Throughout
$K=-K$. Its gauge and an enclosing polygon's cost are
\[
 N_K(x)=\inf\{t>0:x\in tK\},\qquad
 c_K(P)=\sum_{p\in\operatorname{vert}P}N_K(p).
\]
The sum counts distinct actual extreme vertices. Define
\[
 V(K)=\inf_{P\supset K}c_K(P),\qquad
 W(K)=\inf_{\substack{P\supset K,\ P=-P\\
                     P\text{ has four vertices}}}c_K(P).
\]
The latter polygons are genuine quadrilaterals
$\operatorname{conv}\{\pm p,\pm q\}$ with $p,q$ independent. Thus
$V\le W$, and both costs are invariant under invertible linear maps.
Put
\begin{equation}\label{eq:constants}
 \rho=\sqrt2,\quad T=1+\rho,\quad B=T/2,\quad
 \tau=\rho-1,\quad s_0=2-\rho,\quad C_*=3+2\rho.
\end{equation}
We use
\begin{equation}\label{eq:intrinsic}
 \delta(K)=\inf\{\lambda-1:\lambda\ge1,
          \ H\subset AK\subset\lambda H,
          \ A\in\operatorname{GL}_2(\mathbb R)\}.
\end{equation}
There are no translations. The gauge of $H$ is
$N_H(x,y)=\max\{|x|,|y|,|x-y|\}$.

The project-specific imported hypotheses are precisely these.
\begin{description}
\item[\textup{(H1)}] $V(H)=W(H)=C_*$, and every genuine pentagon
enclosing $H$ costs at least $6$~\cite[Theorem~1.1 and Section~5]{Hexagon}.
\item[\textup{(H2)}] Up to cyclic labels and a linear symmetry of $H$,
every minimizing enclosing quadrilateral of $H$ is
\begin{equation}\label{eq:equality}
 \begin{gathered}
 \overline P(Q,S)=\left(
 \left(\frac{T}{T-1},\frac{S}{T-1}\right),(0,Q),
 \left(-\frac{T}{T-1},-\frac{Q}{T-1}\right),(0,-S)\right),
 \\
 Q,S\ge1,\qquad Q+S=T.
 \end{gathered}
\end{equation}
The three images $R^j$, $j=0,1,2$, suffice, where
$R(x,y)=(x-y,x)$~\cite[Lemma~3.1]{Equality}.
\end{description}
These inputs retain their conditional status. In particular, we do not
re-certify their complete earlier proofs. Hypothesis~(H1) uses the
corrected hexagon value proposed in~\cite{Hexagon}, rather than the
value $6$ asserted for affine-regular hexagons in the printed abstract
(arXiv v1 PDF and journal article) and Remark~2 after Theorem~4.1
of~\cite{BL}. All elementary perturbative
reductions needed below are proved in the present article.

\begin{theorem}\label{thm:sharp}
Assume \textup{(H1)} and \textup{(H2)}. Then
\begin{equation}\label{eq:sharp-limit}
 \lim_{r\downarrow0}\ \sup_{\substack{K=-K\\0<\delta(K)\le r}}
 \frac{W(K)-V(K)}{\delta(K)^2}
 = C_{\mathrm{loc}}:=\frac{4+3\sqrt2}{32}.
\end{equation}
The supremum ranges over all planar convex bodies with interior.
Genuine origin-symmetric twelve-gons supply a sequence approaching the
coefficient.
\end{theorem}

The upper assertion means that every $\varepsilon>0$ admits one
neighborhood in which
$W(K)-V(K)\le(C_{\mathrm{loc}}+\varepsilon)\delta(K)^2$ for all
the stated bodies. It is not an exact finite-neighborhood inequality
with coefficient $C_{\mathrm{loc}}$ and no remainder. We give neither
an effective radius nor a classification of all extremizing sequences,
and do not claim that twelve vertices are necessary.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.35]
 \fill[gray!15] (1,0)--(1,1)--(0,1)--(-1,0)--(-1,-1)--(0,-1)--cycle;
 \draw[gray!70] (1,0)--(1,1)--(0,1)--(-1,0)--(-1,-1)--(0,-1)--cycle;
 \draw[dashed,thick] (1.707107,1)--(0,1)--(-1.707107,-.707107)--(0,-1.414214)--cycle;
 \draw[blue!70!black,thick] (1.707107,.853553)--(0,1.207107)--(-1.707107,-.853553)--(0,-1.207107)--cycle;
 \fill (1.707107,1) circle(1pt) node[above right]{$p$};
 \fill (0,1) circle(1pt) node[left]{$q$};
 \fill (-1.707107,-.707107) circle(1pt) node[left]{$r$};
 \fill (0,-1.414214) circle(1pt) node[below]{$s$};
 \fill[blue!70!black] (0,1.207107) circle(1pt) node[above]{$q_c$};
 \node at(.55,.35){$H$};
\end{tikzpicture}
\caption{At $H$, an endpoint member of the noncentral equality family
(dashed) and its centered comparator (blue) have the same cost.
The construction below begins with $q_c=(q-s)/2$ but obtains the other
centered vertex from a full-body convex problem. The diagram uses
$Q=1$, $S=\sqrt2$ in~\eqref{eq:equality}.}
\label{fig:comparison}
\end{figure}

\section{Actual minima and uniform geometric control}
\label{sec:localization}

We first work in the normalized class
\begin{equation}\label{eq:normalized}
 H\subset K\subset(1+h)H,\qquad h\downarrow0.
\end{equation}
All constants in this upper-bound argument are independent of $K$.
The following proof records the elementary inputs adapted
from~\cite[Section~3]{AllBody}.

\begin{lemma}\label{lem:attainment}
Under \textup{(H1)--(H2)}, for all sufficiently small $h$, $V(K)$ is
attained by a genuine quadrilateral. Every actual minimum lies
uniformly close to the compact union of the equality families
in~\eqref{eq:equality}.
\end{lemma}
\begin{proof}
The inclusions give
\begin{equation}\label{eq:rough}
 \frac{N_H}{1+h}\le N_K\le N_H,\qquad
 V(K)\le W(K)\le(1+h)C_*<6.
\end{equation}
Every extreme vertex of an enclosure has gauge at least one: a point
interior to $K$ is interior to the enclosure. Thus six or more vertices
cost at least six. A triangle has the same lower bound. Indeed, if
$\lambda_i>0$ are the barycentric coordinates of the origin in an
enclosing triangle, the point $-p_i/N_K(p_i)$ belongs to that triangle.
Its $i$th coordinate is nonnegative, giving
$N_K(p_i)\ge1/\lambda_i-1$. Hence
$\sum_iN_K(p_i)\ge\sum_i1/\lambda_i-3\ge6$.

An infimizing sequence below six has four or five slots. Bounded cost
and~\eqref{eq:rough} bound every vertex. Fix the number and cyclic
labels and pass to a convergent subsequence. Its hull still encloses
$K$ and has cost at most the infimum. No limiting slot is redundant:
deleting one would remove at least one unit of limiting gauge cost
and contradict the definition of the infimum. This proves attainment.

For a sequence of actual minima with $h\to0$,
\[
 C_*\le c_H(P)\le(1+h)c_K(P)\le(1+h)^2C_*.
\]
A subsequential limiting hull again has no redundant slot. It is a
minimum enclosure of $H$, and (H1) excludes a pentagon. Hypothesis
(H2) identifies it with the stated equality union. Compactness gives
the uniform conclusion and excludes five-vertex minima for all small
$h$.
\end{proof}

Fix one orientation and use counterclockwise labels $(p,q,r,s)$ near
the family~\eqref{eq:equality}. Set
\[
 q=(\xi,Q_0+\xi/2),\quad
 s=(\zeta,-S_0+\zeta/2),\quad z_0=Q_0+S_0,\quad L_0=z_0-1.
\]
The transverse coordinates are chosen so that
$N_H(q)=Q_0+|\xi|/2$ and $N_H(s)=S_0+|\zeta|/2$ exactly in this
neighborhood. Thus the radial gauge records the nonsmooth penalty
without a Taylor expansion.
Define
\begin{equation}\label{eq:G}
 G(z)=z+\frac{2z}{z-1},\qquad
 G(z)-C_* =\frac{(z-T)^2}{z-1}.
\end{equation}

\begin{lemma}[Hexagon coercivity]\label{lem:coercivity}
There are relaxed contact intersections $p^*,r^*$ and nonnegative
$\sigma_p,\sigma_r$ such that
\begin{align}
 |p-p^*|&\le C\sigma_p,& |r-r^*|&\le C\sigma_r,
 \label{eq:vertex-slacks}\\
 c_H(P)&\ge G(z_0)+\tfrac14(|\xi|+|\zeta|)+\sigma_p+\sigma_r.
 \label{eq:coercivity}
\end{align}
The constants are uniform on a fixed neighborhood, including $Q_0=1$
or $S_0=1$.
\end{lemma}
\begin{proof}
In this neighborhood the star rays stay in a compact interior part
of the face from $e_1$ to $(1,1)$, so
\[
 N_H(p)=p_x,\quad N_H(r)=-r_x,\quad
 N_H(q)+N_H(s)=z_0+(|\xi|+|\zeta|)/2.
\]
Necessary side inequalities at $(1,1),-e_1,-(1,1),e_1$ give
\begin{align*}
 M_pp^*&=(Q_0-\xi/2,S_0-\zeta/2)^{\mathsf T},&
 M_p&=\begin{pmatrix}Q_0-1+\xi/2&1-\xi\\S_0-\zeta/2&\zeta-1\end{pmatrix},\\
 M_rr^*&=(Q_0+\xi/2,S_0+\zeta/2)^{\mathsf T},&
 M_r&=\begin{pmatrix}-Q_0-\xi/2&1+\xi\\1-S_0+\zeta/2&-1-\zeta\end{pmatrix}.
\end{align*}
The row slacks $M_p(p-p^*)$ and $M_r(r-r^*)$ are nonnegative.
At $\xi=\zeta=0$ the determinants are $-L_0,L_0$, and the objective
rows $e_1^{\mathsf T}M_p^{-1}$ and $-e_1^{\mathsf T}M_r^{-1}$ both
equal $(1/L_0,1/L_0)$. They remain uniformly positive, with bounded
inverses, on one smaller fixed neighborhood. Set
$\sigma_p=p_x-p_x^*$ and $\sigma_r=r_x^*-r_x$. Each is a positive
combination of its two nonnegative row slacks; this proves
\eqref{eq:vertex-slacks}.

At zero transverse displacement,
\[
 p^*=(z_0/L_0,S_0/L_0),\qquad
 r^*=(-z_0/L_0,-Q_0/L_0).
\]
Differentiating these two contact systems gives
\[
 \partial_\xi p_x^*=\partial_\xi r_x^*
 =-\frac{Q_0-1/2}{L_0^2},\qquad
 \partial_\zeta p_x^*=\partial_\zeta r_x^*
 =-\frac{S_0-1/2}{L_0^2}.
\]
Thus the first transverse derivatives of their difference cancel
for every nearby radial sum. Bounded second derivatives yield
$p_x^*-r_x^*=2z_0/L_0+O((|\xi|+|\zeta|)^2)$. Shrink the transverse
neighborhood once more and absorb this remainder into one quarter
of the radial absolute-value penalty. This proves~\eqref{eq:coercivity}.
\end{proof}

\begin{corollary}\label{cor:radial}
For an actual minimum put $Q=N_K(q)$, $S=N_K(s)$, $z=Q+S$ and
$L=z-1$. Then $Q,S\ge1$, $z-T=O(\sqrt h)$, and
\begin{equation}\label{eq:radial-original}
 q=Q(e_2+O(h)),\quad s=-S(e_2+O(h)),\quad
 p=(z/L,S/L)+O(h),\quad -r=(z/L,Q/L)+O(h).
\end{equation}
The two radial quotients are actual boundary points, and all scaled
errors are uniformly bounded.
\end{corollary}
\begin{proof}
The rough cost gives $c_H(P)\le(1+h)^2C_*$. Lemma~\ref{lem:coercivity}
therefore bounds the transverse coordinates and both slacks by $O(h)$,
and gives $z_0-T=O(\sqrt h)$. The gauge comparison gives
$Q-Q_0,S-S_0=O(h)$. Substitute these into the bounded contact systems,
then divide by the actual gauges. This proves the claims.
\end{proof}

\section{An exact centered-star certificate}
\label{sec:certificate}

The next reduction uses the whole body. It avoids selecting finitely
many putative contacts and subsequently repairing their enclosure.
For the actual minimum in~\eqref{eq:radial-original}, put
$q_c=(q-s)/2$. Fixing $q_c$, seek the least-gauge vertex $p_c$ of a
centered enclosing quadrilateral.

\begin{lemma}\label{lem:exact-certificate}
There are actual contacts $a_K=(1,1)+O(h)$ and $d_K=e_1+O(h)$ in
$K$, and an actual polar form $m=(1,0)+O(h)$, with the following
properties. The quadrilateral
$\operatorname{conv}\{p_c,q_c,-p_c,-q_c\}$ contains $K$, and
$m\cdot p_c=N_K(p_c)$. Its star is exactly
\[
 p_c=(q_ca_K)\cap((-q_c)d_K).
\]
Let $p_a=(qa_K)\cap(sd_K)$ and
$p_b=((-s)a_K)\cap((-q)d_K)$; notation denotes line intersections.
Then
\begin{equation}\label{eq:certificate-inequality}
 0\le W(K)-V(K)\le
 2m\cdot p_c-m\cdot p_a-m\cdot p_b
 -\epsilon_p-\epsilon_r-\mathcal R,
\end{equation}
where
\[
 \epsilon_p=N_K(p)-m\cdot p_a\ge0,\quad
 \epsilon_r=N_K(r)-m\cdot p_b\ge0,\quad
 \mathcal R=z-2N_K(q_c)\ge0.
\]
Neither $p_a$ nor $p_b$ is required to be feasible.
\end{lemma}
\begin{proof}
The two nonopposite side residuals are
\[
 F_1(x;k)=\det(q_c-x,k-x),\qquad
 F_2(x;k)=\det(x+q_c,k+q_c),\qquad k\in K.
\]
They are affine in $x$. Thus $g_i(x)=\max_{k\in K}[-F_i(x;k)]$
are finite continuous convex functions. The constraints $g_i\le0$
describe exactly genuine centered enclosures with these radial
vertices. To check genuineness, evaluate at $k=0$ to get
$\det(x,q_c)\ge0$. If equality held, testing $F_1$ at both signs
of a disk in $K$ would force $x=q_c$, and testing $F_2$ would then
force $q_c=0$, a contradiction. Opposite sides follow from symmetry.

There is uniform strict feasibility. Write $q_c=(O(h),b+O(h))$ with
$b=z/2$ near $B>1$. For $x=(A,0)$, the coefficients of $A$ in the
two residuals are $(q_c)_y-k_y$ and $(q_c)_y+k_y$. Both have a fixed
positive lower bound on $K$; all remaining terms are bounded. A fixed
large $A$ is strictly feasible. Slater's condition holds, and gauge
coercivity gives an attained minimum.

At $H$, with $q_c=be_2$, necessary contacts $(1,1),e_1$ give
\[
 (b-1)x_x+x_y\ge b,\qquad bx_x-x_y\ge b.
\]
Their sum and $N_H(x)\ge x_x$ give the unique oriented optimum
\[
 p_H(b)=\left(\frac{2b}{2b-1},\frac b{2b-1}\right).
\]
It is feasible. Here is the value-convergence argument needed before
localizing the perturbed optimum. Uniformly for $b$ near $B$, the
residuals of $p_H(b)$ at all $k\in K$ are at least $-C_0h$: compare
$q_c$ with $be_2$ and $k$ with $k/(1+h)\in H$. Replacing $p_H(b)$ by
\[
 x_h=p_H(b)+C_1he_1
\]
increases the two residuals by
$C_1h[(q_c)_y-k_y]$ and $C_1h[(q_c)_y+k_y]$, respectively.
Their bracketed factors have a common positive lower bound. A fixed
large $C_1$ therefore makes $x_h$ feasible and gives
$N_K(x_h)\le N_H(p_H(b))+O(h)$.

Consequently any sequence of optimum stars is bounded. Every
subsequential limit, with $b\to b_0$, is feasible for $H$ with radial
vertex $b_0e_2$ and has gauge at most $N_H(p_H(b_0))$.
Uniqueness of the displayed $H$-optimum forces this limit to equal
$p_H(b_0)$. The same subsequence argument gives convergence uniformly
over the localized family. Only now do the final side normals lie
in fixed compact subsets of the interior normal cones at $(1,1)$
and $e_1$.

For clarity, the quantitative exposure step is elementary. On such a
compact normal family,
\begin{equation}\label{eq:exposure}
 n\cdot(u-w)\ge c|u-w|\qquad(w\in H)
\end{equation}
uniformly at the relevant vertex $u$. Check the finitely many other
vertices and use convex combinations. If $k$ maximizes $n\cdot k$ on
$K$, then $k/(1+h)\in H$ and its exposure deficit is $O(h)$.
Equation~\eqref{eq:exposure} gives $k=u+O(h)$, including nonunique
exposed faces. The polar argument is identical: from
$(1+h)^{-1}H^\circ\subset K^\circ\subset H^\circ$ and the unique
polar vertex exposed by the compact star-ray family, each maximizing
polar form is $(1,0)+O(h)$.

The subgradient form of Slater--KKT duality~\cite[Section~28]{Convex}
supplies a gauge subgradient $m\in K^\circ$, satisfying
$m\cdot p_c=N_K(p_c)$, two nonnegative multipliers, and subgradients
of $g_1,g_2$. A support-function subgradient is a convex combination
of active body points' residual gradients. Those gradients depend
affinely on the body point, and the active point set is a convex
exposed face of $K$. Its convex combination is therefore one actual
point of that face. Denote the two resulting contacts by $a_K,d_K$.
Exposure gives the stated $O(h)$ bounds.

The two baseline inward wedge rows are $(b-1,1)$ and $(b,-1)$.
They represent $(1,0)$ with both coefficients $1/(2b-1)>0$.
Independence and continuity make both KKT coefficients uniformly
positive. Complementary slackness activates both line equations,
so their intersection is exactly $p_c$. The bounded inverses now
give $p_c=p_H(b)+O(h)$; this rate was not inferred from compactness
alone. Full containment was established by the convex program.

For the actual unrestricted star, necessary containment at $a_K,d_K$
gives two inward wedge inequalities. At $h=0$ their normals are
$(Q-1,1)$ and $(S,-1)$; they represent $m_0=(1,0)$ with both
coefficients $1/L$. These weights are continuous in the nearby
contact data and in $(Q,S,h)$. Their positive lower bound on the
complete compact equality interval persists, including $Q=1$ or
$S=1$. Consequently
$N_K(p)\ge m\cdot p\ge m\cdot p_a$. Apply the same argument to
$-r$ with radial vertices $-s,-q$ to obtain
$N_K(r)\ge m\cdot p_b$. Finally gauge convexity gives
$2N_K(q_c)\le Q+S$. Subtract these lower bounds from the actual
centered enclosure's cost to obtain~\eqref{eq:certificate-inequality}.
\end{proof}

\section{The mixed-radial comparison and retained excesses}
\label{sec:comparison}

We now change charts explicitly. First apply the fixed symmetry
\begin{equation}\label{eq:fixed-symmetry}
 R^2(x,y)=(-y,x-y).
\end{equation}
It sends $((1,1),e_1,e_2)$ to $(-e_1,e_2,-(1,1))$, and sends the
polar form $(1,0)$ to $(-1,1)$. Only after this fixed change do we
apply the contact-anchor map $B_h=I+O(h)$ sending the two perturbed
actual contacts to $-e_1,e_2$. Write $K'=B_hR^2K$. The map
$A_h=B_h^{-1}=I+hX_h$ satisfies the exact sandwich
\begin{equation}\label{eq:anchored-sandwich}
 H\subset A_hK'\subset(1+h)H.
\end{equation}
We suppress primes on gauges and vertices in this chart. The
coefficients of $X_h$ are bounded, but need not converge or vary
smoothly before a subsequence is chosen.

The notation becomes
\begin{equation}\label{eq:anchored-coordinates}
 \begin{gathered}
 q=-Qx,\quad s=Sy,\quad
 \bar v=\frac{Qx+Sy}{z}=\frac{s-q}{z}=(1-a_1h,1-a_2h),\\
 u=a_2-a_1,\quad q_c=-\frac z2\bar v,\quad
 n=(-1+hE,1-hF),\quad \sigma=E-F.
 \end{gathered}
\end{equation}
All scaled coefficients are uniformly bounded. Since the actual
anchors $-e_1,e_2$ belong to $K'$, we have $E,F\ge0$ exactly.

The relaxed star $p_a=(q,-e_1)\cap(s,e_2)$ solves
\begin{equation}\label{eq:contact-matrix}
 \begin{pmatrix}q_y&-q_x-1\\s_y-1&-s_x\end{pmatrix}p_a
   =\begin{pmatrix}-q_y\\-s_x\end{pmatrix}.
\end{equation}
For the actual $p$, the first row is a $\ge$ inequality and the
second a $\le$ inequality. Thus the inward normals are the first
row and the negative of the second. The unsigned equality matrix
is used only to compute intersections.

\begin{lemma}[Complete quadratic cancellation]\label{lem:cancellation}
Uniformly on the localized family,
\begin{equation}\label{eq:D-expansion}
 \mathcal D:=2n\cdot p_c-n\cdot p_a-n\cdot p_b
 =h^2\frac{(Q-S)^2zu[\sigma(z-1)-zu]}{2(z-1)^3}+O(h^3).
\end{equation}
In particular, this holds when the two radial boundary points $x,y$
are different, and when $Q-S$ tends to zero.
\end{lemma}
\begin{proof}
Write
\[
 x=\bar v+(S/z)h(\alpha_0,\beta_0),\qquad
 y=\bar v-(Q/z)h(\alpha_0,\beta_0).
\]
The contrast parameters are bounded. For each of the three contact
systems write $M=M_0+hM_1$, $c=c_0+hc_1$. Its Taylor coefficients are
\[
 p_0=M_0^{-1}c_0,\quad
 p_1=M_0^{-1}(c_1-M_1p_0),\quad
 p_2=-M_0^{-1}M_1p_1.
\]
Apply these formulas to~\eqref{eq:contact-matrix}, its swapped system,
and the centered system. For $\Delta p=2p_c-p_a-p_b$, the constant
vector is zero, while
\begin{align}
 [\Delta p]_1&=\frac{(Q-S)^2zu}{2L^2}(1,1),
 \label{eq:first-vector}\\
 (-1,1)\cdot[\Delta p]_2&=-\frac{(Q-S)^2z^2u^2}{2L^3}.
 \label{eq:second-vector}
\end{align}
Every term involving $\alpha_0,\beta_0$ cancels. The first vector
is generally nonzero; it is annihilated by $(-1,1)$ and contributes
$(Q-S)^2zu\sigma/(2L^2)$ when paired with $(E,-F)$.
This proves the coefficient in~\eqref{eq:D-expansion}.
All limiting contact determinants are bounded away from zero on a
fixed compact parameter box. The rational solutions have uniformly
bounded third derivatives there, proving the stated remainder even
when the scaled coefficients depend arbitrarily on $h$.
\end{proof}

\begin{corollary}\label{cor:excess}
The two gauge excesses, all four directed contact residuals at
$-e_1,e_2$, and the radial convexity loss are $O(h^2)$. Moreover
\begin{equation}\label{eq:actual-star-boundary}
 p-p_a=O(h^2),\quad -r-p_b=O(h^2),\qquad
 n\cdot\frac{p}{N_K(p)}=1-O(h^2),\quad
 n\cdot\frac{-r}{N_K(r)}=1-O(h^2).
\end{equation}
\end{corollary}
\begin{proof}
For example,
\[
 \epsilon_p=[N_K(p)-n\cdot p]+[n\cdot(p-p_a)].
\]
The first bracket is a gauge excess. The second is a positive
combination of the two nonnegative, correctly directed wedge
residuals. Its two coefficients have a uniform positive lower bound.
The same holds for $-r$. By~\eqref{eq:certificate-inequality} and
\eqref{eq:D-expansion}, the sum of these nonnegative quantities and
$\mathcal R$ is $O(h^2)$. Bounded inverses of the contact systems
control the full star differences. The actual star gauges are bounded
below, so division gives the last two assertions.
\end{proof}

The retained losses are essential. Discarding them would leave a
quadratic comparison, but would remove the accurate actual-contact
information used next.

\section{Actual intrinsic metric rows and the upper bound}
\label{sec:metric-upper}

Write
\[
 X_h=\begin{pmatrix}\alpha&\beta\\\gamma&\omega\end{pmatrix},\qquad
 D_X=\alpha-\gamma,\quad J=\omega-\beta,\quad M=\max(Q,S).
\]
The following inequalities use actual points or actual enclosing
sides. They do not presume a short facet of the body.

\begin{lemma}\label{lem:metric-rows}
With $t_h=M/z$,
\begin{equation}\label{eq:metric-profile}
 D_X\ge-\frac1{M-1}-O(h),\qquad
 \sigma\le\frac1{t_h}+\frac1{M-1}+O(h).
\end{equation}
\end{lemma}
\begin{proof}
Select the actual enclosing side at anchor $-e_1$ adjacent to the
radial gauge $M$. It may be a side of $-P$; symmetry gives
$K'\subset P\cap(-P)$. Corollary~\ref{cor:excess} makes its
normalized outward form
\[
 \ell_K=(-1+O(h^2),\theta+O(h)),\qquad \theta=1-1/M.
\]
Indeed, $-e_1\in K'$ gives $(\ell_K)_1\ge-1$, while its
$O(h^2)$ directed residual and the bounded, nonzero normalizing side
length give $(\ell_K)_1\le-1+O(h^2)$.
Evaluate $\ell_K$ at $A_h^{-1}(-e_1)\in K'$ to obtain
$\alpha-\theta\gamma\ge-O(h)$. The actual anchor $e_1\in K'$
and the outer $x$-strip give $\alpha\le1$. Therefore
\[
 D_X=\frac{\alpha-\theta\gamma}{\theta}
              -\frac{1-\theta}{\theta}\alpha
       \ge-\frac1{M-1}-O(h).
\]
Here $M\ge z/2\to B>1$, so no small denominator occurs.

For the outer row take the actual star representative with larger
edge parameter $t_h=M/z$: it is $p$ when $S=M$, and $-r$ when $Q=M$.
Its actual radial boundary point $k$ satisfies
\[
 k=(-t_h,1-t_h)+O(h),\qquad n\cdot k=1-O(h^2).
\]
Hence
$k_y-k_x=1+h(F+\sigma t_h)+O(h^2)$. The outer $y-x$ strip in
\eqref{eq:anchored-sandwich} gives
\begin{equation}\label{eq:outer-star-row}
 F+\sigma t_h+t_hD_X+(1-t_h)J\le1+O(h).
\end{equation}
The same actual polar form evaluated at $A_h^{-1}e_2\in K'$ gives
$J+F\ge-O(h)$. Using $F\ge0$ in~\eqref{eq:outer-star-row} yields
\[
 \sigma\le\frac1{t_h}-D_X-F+O(h)
 \le\frac1{t_h}+\frac1{M-1}+O(h).
\]
The short-side row and outer-star row can come from different stars;
both are legitimate because their two excesses were separately
controlled. Using $M/T$ prematurely in place of $M/z$ would give
only $O(\sqrt h)$ positional control and is not used here.
\end{proof}

\begin{proposition}\label{prop:upper}
Under \textup{(H1)--(H2)}, the limsup in~\eqref{eq:sharp-limit} is
at most $C_{\mathrm{loc}}$.
\end{proposition}
\begin{proof}
Take any sequence with $0<\delta(K)\to0$, and choose sandwich
parameters $h/\delta(K)\to1$. Normalize as in~\eqref{eq:normalized}.
Pass to one of the finitely many orientations and a convergent
subsequence of all bounded scaled coefficients. No continuous choice
of contacts or differentiable path of minimizers is required.

The symmetry $(x,y)\mapsto(-y,-x)$ with cyclic relabeling exchanges
the anchors and $E,F$, changing $(u,\sigma)$ to $(-u,-\sigma)$.
Arrange $u\ge0$. In the limit $z=T$ and $M\in[B,\rho]$. Set
\[
 k_0=M-1,\quad t=M/T,\quad
 \lambda=\frac{2M-T}{\tau}\in[0,1],\quad v_0=\lambda u\ge0.
\]
The exact factorizations
\begin{equation}\label{eq:lambda-bounds}
 \frac1{s_0}-\frac\lambda t
 =\frac{(\rho-M)T^3}{\rho M}\ge0,\qquad
 T-\frac\lambda{k_0}
 =\frac{(\rho-M)T}{M-1}\ge0
\end{equation}
and Lemma~\ref{lem:metric-rows}, multiplied by $\lambda\ge0$, imply
$\lambda\sigma\le1/s_0+T$. For $u\ge0$ the coefficient in
\eqref{eq:D-expansion} is increasing in $\sigma$, so the direction
of this substitution is fixed. Write $X_0=s_0\lambda\sigma$.
If $X_0<0$, then $v_0(X_0-v_0)\le0$; otherwise completing a square
gives $v_0(X_0-v_0)\le X_0^2/4$. The coefficient in
\eqref{eq:D-expansion}, after taking the limit, is
\[
 \frac{v_0[s_0(\lambda\sigma)-v_0]}{4\rho}
 \le\frac{s_0^2(1/s_0+T)^2}{16\rho}
 =\frac{T^2}{16\rho}=\frac{4+3\rho}{32}.
\]
Replacing $z$ by $T$ here causes only an $o(h^2)$ error, after the
uniform expansion was established at actual $z$. If $Q-S\to0$,
the exact factor $(Q-S)^2$ in~\eqref{eq:D-expansion} gives $o(h^2)$
directly. There is no division by $\lambda$.

This sequential statement gives a single neighborhood for every
coefficient $C_{\mathrm{loc}}+\varepsilon$: otherwise choose a
sequence of excessive quotients and apply the preceding argument.
Finally $h/\delta(K)\to1$ transfers the bound to the intrinsic
distance. The proof includes arbitrary contact switches, curved
caps, unbounded face counts, and arbitrary relative deformation scales.
\end{proof}

\section{A twelve-gon family and feasible comparisons}
\label{sec:family}

Fix $\eta>0$ sufficiently small and keep it fixed while $e\downarrow0$.
Put
\begin{equation}\label{eq:family-parameters}
 G_0=2+\rho,\quad s_*=s_0+\eta,\quad
 m_*=T+1/s_*-\eta,\quad u_*=s_0m_*/2,\quad
 a_*=T-u_*.
\end{equation}
The stars on these constants distinguish them from vertices and
temporary coordinates used above. Define
\begin{equation}\label{eq:twelve-family}
 \begin{gathered}
 M_e=\begin{pmatrix}1+e&0\\G_0e&1\end{pmatrix},\qquad
 j_e=M_e^{-1}(1,1)=\frac{(1,1-Te)}{1+e},\\
 v_e=(1-a_*e,1-Te),\quad
 z_e=(-s_*,1-s_*+s_*m_*e),\quad
 w_e=(-1+\rho e,2Te),\\
 K_{e,\eta}=\operatorname{conv}\{\pm e_1,\pm j_e,\pm v_e,
                              \pm e_2,\pm z_e,\pm w_e\}.
 \end{gathered}
\end{equation}
At $\eta=0$, $a_*=B\in(1,2)$, $m_*>G_0$ and $s_*=s_0$.
For small fixed positive $\eta$, $1<a_*<2$, $m_*>G_0$ and
$s_*>s_0$. All small-$e$ constants below may depend on this fixed
$\eta$; no uniform effective threshold is asserted.

\begin{lemma}\label{lem:twelve-geometry}
For all sufficiently small $e>0$, the body in~\eqref{eq:twelve-family}
has twelve genuine vertices in the displayed half-order
$e_1,j_e,v_e,e_2,z_e,w_e,-e_1$. With
$A=1-a_*e$, $D=1-Te$, and $q_*=1-s_*$, its representative facet
forms are
\begin{equation}\label{eq:twelve-facets}
 \begin{aligned}
 f_0&=(1,e/D),&
 f_j&=\left(1/a_*,\frac{a_*-1+a_*e}{a_*D}\right),&
 n_1&=(Te/A,1),\\
 n_u&=(-1+m_*e,1),&
 n_4&=(-1,1/G_0),\\
 n_l&=\frac{(-q_*+(2T-s_*m_*)e,\ q_*-\rho e)}
 {q_*+[s_*(m_*-G_0)-\rho]e-\rho s_*m_*e^2}.
 \end{aligned}
\end{equation}
The gauge is the maximum of their absolute values.
\end{lemma}
\begin{proof}
In order at $j_e,v_e,e_2,z_e,w_e,-e_1$, the six distinct turns are
\begin{gather*}
 \frac{(a_*-1)eD}{1+e},\qquad
 \frac{e(1-G_0a_*e)}{1+e},\qquad
 s_*[1+(u_*-m_*)e+a_*m_*e^2],\\
 s_*e(m_*-G_0-\rho m_*e),\qquad
 G_0(1-s_*)e-\rho s_*m_*e^2,\qquad \rho e.
\end{gather*}
Their leading nonzero coefficients are positive. The rays have the
stated cyclic order; in particular $j_e$ precedes $v_e$, and their
determinant is $a_*eD/(1+e)>0$. Thus the polygon is strictly convex.
Each form in~\eqref{eq:twelve-facets} equals one at its two adjacent
endpoints. Its denominator has positive limit after the indicated
exact cancellation on the short $j_e$--$v_e$ edge. The strict turns
and cyclic order give the stated support orientation.
\end{proof}

For $Q,S>0$, $Z=Q+S$ close to $T$, define
\begin{equation}\label{eq:contact-family}
 \begin{split}
 p(Q,S)&=\frac{(AS[(A-D)Q-1],\ DQ[1+(A-D)S])}{AQ+DS-1},\\
 P(Q,S)&=(p(Q,S),-Qv_e,-p(S,Q),Sv_e),\\
 F_e(Q,S)&=Z+n_u\cdot p(Q,S)+n_u\cdot p(S,Q).
 \end{split}
\end{equation}
These intersections use the actual contacts $-e_1,e_2$ and their
opposites. The two branches are
\begin{equation}\label{eq:two-branches}
 P_c(Z)=P(Z/2,Z/2),\qquad
 P_a(Z)=P(1+\eta,Z-1-\eta).
\end{equation}

\begin{lemma}\label{lem:feasible-comparisons}
For each fixed sufficiently small $\eta>0$, there is a fixed closed
interval $I_\eta$ about $T$ on which both branches
in~\eqref{eq:two-branches} are genuine enclosures of all
$K_{e,\eta}$ for every sufficiently small $e>0$. Their actual costs
are the corresponding $F_e$ values.
\end{lemma}
\begin{proof}
At $e=0$, $p(Q,S)=(-S,Q)/(Z-1)$ and both quadrilaterals have strictly
positive turns. The four anchor side incidences are exact. The
auxiliary points $\pm j_e$ have strict limiting containment because
both $Q,S>1$ on these branches. The only additional short-corner
margins have first coefficients
\begin{equation}\label{eq:w-margins}
 \frac{Z(2T-G_0Q)}{Z-1},\qquad
 \frac{Z(2T-G_0S)}{Z-1}.
\end{equation}
They are positive at $Z=T$: the offcenter branch has
$S=\rho-\eta$, and $G_0\rho=2T$. The long-edge point has strict
limiting containment slack. Every remaining nonincident side test
has positive limiting slack. A finite list, continuity, and shrinking
$I_\eta$ establish full containment.

At the stars the only coalescing gauge competitor is $n_l$. Put
$\chi=s_*(m_*-G_0)/(1-s_*)>0$. Then
\[
 n_l=(-1+G_0e,1-\chi e)+O(e^2),
\]
and
\begin{equation}\label{eq:star-gauge-margin}
 (n_u-n_l)\cdot p(Q,S)
 =\frac{e(m_*-G_0)[s_*Q-(1-s_*)S]}{(1-s_*)(Z-1)}+O(e^2).
\end{equation}
Both margins are positive since $s_*>\max(Q,S)/Z$ on a suitable
collar. The other signed comparisons have fixed positive gaps.
The radial gauges are exactly $Q,S$, because $v_e$ is an actual body
vertex. This proves the cost assertion.
\end{proof}

The choice $Q=1+\eta$ is essential. At $Q=1,S=\rho$, the directed
containment residual of $-j_e$ on the side from $p$ to $-v_e$ has
first coefficient $T(1-a_*)/(T-1)<0$. Thus the endpoint $Q=1$ is
infeasible here. The fixed positive $\eta$ supplies the limiting
slack used in Lemma~\ref{lem:feasible-comparisons}.

\section{The actual global centered minimum}
\label{sec:global-W}

A feasible centered construction alone does not determine $W$.
We first bound every centered enclosure in its main neighborhood,
then exclude both competing limiting orientations.

\begin{lemma}\label{lem:main-W}
The minimum among centered enclosures in the main neighborhood is
\begin{equation}\label{eq:main-scalar-W}
 \min_{Z\in I_\eta}F_e(Z/2,Z/2).
\end{equation}
\end{lemma}
\begin{proof}
The two actual facets through $v_e$ are $f_j,n_1$. Their limiting
forms are $(1/a_*,(a_*-1)/a_*)$ and $(0,1)$, and
\[
 (1/2,1/2)=\frac{a_*}{2}(1/a_*,(a_*-1)/a_*)
                       +(1-a_*/2)(0,1).
\]
Since $1<a_*<2$, choose their exact convex combination $L_e$ with
equal components and $L_e\cdot v_e=1$; its weights stay bounded
away from zero. For a radial vertex near $-Bv_e$ use coordinates
$Q=-L_e\cdot q$ and $\xi=(f_j-n_1)\cdot q$. The two valid forms
give $N_K(q)\ge Q+c|\xi|$ for one fixed $c>0$, and $\xi=0$ means
$q=-Qv_e$.

Necessary contacts $-e_1,e_2$ and the polar form $n_u$ bound the
selected two-star sum by its smooth relaxed intersection value.
The dual wedge weights remain positive. At $e=0$ the transverse
direction at fixed $Q$ is proportional to $(1,-1)$; direct
differentiation of the two contact equations shows that the
selected sum's transverse derivative vanishes at $\xi=0$ for every
nearby $Q$. First choose an outer transverse collar on which this
derivative is smaller in absolute value than the radial cusp penalty,
then an inner collar whose reset segments remain inside it. Integrating
along a reset segment bounds every actual centered cost below by
$F_e(Q,Q)+c'|\xi|$. No relaxed reset polygon is assumed feasible.
Lemma~\ref{lem:feasible-comparisons} supplies matching feasible
centered polygons, proving~\eqref{eq:main-scalar-W}.
\end{proof}

\begin{lemma}\label{lem:competing-W}
Every sequence of centered enclosures localizing at either other
centered $H$-minimum has cost at least
\begin{equation}\label{eq:competing-coefficients}
 C_*+\kappa_je+o(e),\qquad
 \kappa_0=G_0-a_*/2,\quad \kappa_1=B(-2a_*+\tau).
\end{equation}
The index $1$ gives a sufficient lower coefficient, not an assertion
of the exact branch derivative.
\end{lemma}
\begin{proof}
We give the required new-parameter calculation explicitly. Set
\[
 K_e^0=\operatorname{conv}\{\pm e_1,\pm e_2,\pm v_e,\pm w_e\}.
\]
In the general splitting notation
\[
 v=(1+\alpha e,1+\beta e),\qquad w=(-1+\gamma e,de),
\]
the present values are
\begin{equation}\label{eq:general-substitution}
 \alpha=-a_*,\qquad \beta=-T,\qquad \gamma=\rho,\qquad d=2T.
\end{equation}
Only $0<\gamma<d$ is needed in the local calculations below. In
particular, no specialized assertion requiring $\gamma<1$ or
$d=\gamma+1$ is being invoked. The argument adapts the necessary-
contact and clipping calculations of~\cite[Sections~3--4]{NoLinear}.

\emph{Orientation $0$: a balanced cusp reset.}
Set $C=1-\gamma e$. The old forms at the $e_2$ vertex are
\[
 n_1=(Te/A,1),\qquad n_2=(-(1-de)/C,1).
\]
Use their exact balanced functional and transverse coordinate
\[
 L_e^0=\tfrac12n_1+\tfrac12n_2,\qquad
 Q=L_e^0\cdot q,\qquad \xi=(n_1-n_2)\cdot q.
\]
Both weights are positive. Near $Be_2$ these are the only active
radial forms, so $N_{K_e^0}(q)=Q+|\xi|/2$ exactly. At $e=0$ they
give $q=(\xi,Q+\xi/2)$, and $\xi=0$ means $q=Qe_2$ for every
small $e$. Write $q=(q_x,q_y)$ and use the necessary contacts
$v=(A,D)$ and $-w=(C,-de)$. The relaxed positive star $p_e^0$
solves the two \emph{inward} contact equations
\[
 U_e^0p_e^0=c_e^0,\qquad
 U_e^0=\begin{pmatrix}q_y-D&A-q_x\\q_y-de&-C-q_x\end{pmatrix},\qquad
 c_e^0=\begin{pmatrix}Aq_y-Dq_x\\Cq_y+deq_x\end{pmatrix}.
\]
An actual star satisfies $U_e^0p\ge c_e^0$. At $e=\xi=0$, the
selected form $n_0=(1,a_*e/D)$ is a positive combination of these
rows with both weights $1/(2Q-1)$. The weights remain uniformly
positive on a fixed collar. Negating the same system handles the
opposite star $-p$; hence their combined gauge is bounded below by
$\Sigma_e^0(Q,\xi)=2n_0\cdot p_e^0$.

Differentiating the displayed system at $e=\xi=0$ gives
$\partial_\xi\Sigma_0^0(Q,0)=0$ for every nearby $Q$.
For example, its limiting rows are
$(Q-1+\xi/2,1-\xi)$ and $(Q+\xi/2,-1-\xi)$, with
right-hand sides $Q-\xi/2,Q+\xi/2$; their solution has
$\partial_\xi(p_0^0)_x|_{\xi=0}=0$.
By continuity, choose an outer collar on which
$|\partial_\xi\Sigma_e^0|\le1/2$, then an inner collar whose
segments to $\xi=0$ stay inside it. Every actual centered polygon
in this inner collar has cost at least
\[
 2Q+|\xi|+\Sigma_e^0(Q,\xi)
 \ge 2Q+\Sigma_e^0(Q,0)+|\xi|/2.
\]
This is a reset of a lower function; no feasibility of $p_e^0$ is
assumed. At the reset set $Z=2Q$. Solving gives
\[
 (p_e^0)_x=\frac{ACZ}{A(Q-de)-C(D-Q)},\qquad
 (p_e^0)_y=Q+(D-Q)(p_e^0)_x/A.
\]
Expansion of $2Q+2n_0\cdot p_e^0$ is
\begin{equation}\label{eq:old-zero-lower}
 G(Z)+e\frac{Z[a_*-2T+2d-\gamma Z]}{(Z-1)^2}+O(e^2).
\end{equation}

\emph{Orientation $1$: a clamp of the full objective.} Put
$\theta=\gamma/d$ and write the retained radial vertex as
$q=(-Q+\theta y,y)$. The three locally competing old forms are
$-n_0,n_2,n_4$, where $n_4=(-1,\theta)$. Their radial excess is
exactly
\[
 N_{K_e^0}(q)-Q
 =\max\{0,-A_ey,B_e(y-dQe)\},\quad
 A_e=\theta+a_*e/D>0,\quad
 B_e=(1-\theta)/(1-\gamma e)>0.
\]
Let $q_x=-Q+\theta y$. The inward equations at $e_2,v$ are
\[
 U_e^1p_e^1=c_e^1,\qquad
 U_e^1=\begin{pmatrix}y-1&-q_x\\y+D&-A-q_x\end{pmatrix},\qquad
 c_e^1=\begin{pmatrix}-q_x\\Ay-Dq_x\end{pmatrix}.
\]
Again an actual star satisfies the two inward inequalities. The
selected form $n_1$ has both dual weights $1/(2Q-1)$ at $e=y=0$,
and they stay positive on a fixed collar. Negating the body points
and the star gives the opposite contact system, with selected form
$-n_1$ at $-p$ and the same scalar lower bound.
Thus \emph{both} stars are included in
$\Sigma_e^1(Q,y)=2n_1\cdot p_e^1$, and the full lower objective is
\[
 \mathcal J_e^1(Q,y)=2Q+
 2\max\{0,-A_ey,B_e(y-dQe)\}+\Sigma_e^1(Q,y).
\]
Direct differentiation of this contact system gives
\[
 \partial_y\Sigma_0^1(Q,0)=\frac{2(2\theta-1)}{(2Q-1)^2}.
\]
At $Q=B$, the exterior derivatives of $\mathcal J_0^1$ are
$-2\theta+(2\theta-1)=-1$ on the left and
$2(1-\theta)+(2\theta-1)=1$ on the right. Choose an outer collar
about $(Q,y)=(B,0)$ first. Continuity of the rational star solution
and of $A_e,B_e$ gives, throughout it for small $e$,
\[
 \partial_y\Sigma_e^1-2A_e\le-\tfrac12,\qquad
 \partial_y\Sigma_e^1+2B_e\ge\tfrac12.
\]
On $y<0$ only $-A_ey$ is active in the maximum, and on $y>dQe$
only $B_e(y-dQe)$ is active. Integrating the preceding inequalities
therefore yields
\[
 \mathcal J_e^1(Q,y)\ge
 \begin{cases}
  \mathcal J_e^1(Q,0)+|y|/2,&y<0,\\
  \mathcal J_e^1(Q,dQe)+(y-dQe)/2,&y>dQe.
 \end{cases}
\]
Choose the inner collar only afterward; its segments to the plateau
$[0,dQe]$ remain in the outer collar for all small $e$. Thus every
nearby actual centered polygon is bounded below by the clamped
\emph{full} objective. No $O(e)$ displacement has been assumed.

After clamping write $y=de\upsilon$, $0\le\upsilon\le Q$ and
$Z=2Q$. The radial excess is zero, and expansion of the same two
star equations gives the first coefficient
\begin{equation}\label{eq:plateau-first}
 \frac{Z(-2a_*+T)+2(2\gamma-d)\upsilon}{(Z-1)^2},\qquad
 0\le\upsilon\le Q=Z/2.
\end{equation}
The denominators have fixed positive limits, so this expansion is
uniform on the clamped compact interval. Since $2\gamma-d=-2$,
minimizing this lower coefficient gives
$Z(-2a_*+\tau)/(Z-1)^2$.

For either orientation, the resulting first function $h_j(Z)$ is
Lipschitz on a fixed radial collar and the remainder is $O(e^2)$
uniformly after reset or clipping. The identity in~\eqref{eq:G}
absorbs $e[h_j(Z)-h_j(T)]$ by square completion. Thus all actual
centered enclosures of the old body in those neighborhoods satisfy
\begin{equation}\label{eq:old-H-bounds}
 c_{K_e^0}(P)\ge C_*+\kappa_j^{\mathrm{old}}e-Ce^2,\qquad
 \kappa_0^{\mathrm{old}}=B(a_*+\rho),\quad
 \kappa_1^{\mathrm{old}}=B(-2a_*+\tau).
\end{equation}
This controls arbitrary radial drift.

It remains to transfer a lower bound to the larger twelve-gon,
whose gauge is smaller. Its relevant new forms satisfy
\begin{align}
 n_0-f_0&=(0,(a_*-1)e/D),\label{eq:gauge-transfer-first}\\
 n_2-n_u&=((G_0-m_*)e+O(e^2),0),\nonumber\\
 n_2-n_l&=(O(e^2),\chi e+O(e^2)),\qquad
 \chi=\frac{s_*(m_*-G_0)}{1-s_*}>0.\label{eq:gauge-transfer-second}
\end{align}
Near the $e_2$ axis compare the old forms $n_1,n_2$ with $n_1,n_u$;
the radial gauge loss is at most $Ce|x|+Ce^2=o(e)$ along every
bounded localizing sequence. Near the $e_1$ axis compare
$-n_0,n_2,n_4$ with $-f_0,n_l,n_4$; the loss is at most
$Ce|y|+Ce^2=o(e)$. Opposite rays follow by symmetry. No convergence
rate for the radial sequence is needed.

At orientation-$0$ stars, the old active form is $n_0$ and the new
one is $f_0$, with fixed gaps from other forms. The two-star loss is
$B\rho(a_*-1)e+o(e)$. Subtracting it from
$\kappa_0^{\mathrm{old}}$ gives
\[
 \kappa_0=B(a_*+\rho)-B\rho(a_*-1)=G_0-a_*/2.
\]
At orientation-$1$ stars, $n_1$ remains the common actual active
form. The lower coefficient $\kappa_1^{\mathrm{old}}$ therefore survives.
This proves~\eqref{eq:competing-coefficients}.
\end{proof}

\begin{proposition}\label{prop:global-W}
For each fixed sufficiently small $\eta>0$ and all sufficiently
small $e>0$,
\begin{equation}\label{eq:actual-W}
 W(K_{e,\eta})=\min_{Z\in I_\eta}F_e(Z/2,Z/2).
\end{equation}
\end{proposition}
\begin{proof}
Centered minima are attained by compactness: bounded cost bounds
their two generating vertices, and a limiting hull containing a
full-dimensional body is a genuine quadrilateral. The same gauge
and enclosure comparisons prove continuity at $H$. By (H1)--(H2),
every sequence of centered minimizers for $K_{e,\eta}\to H$ has a
subsequence approaching one of the three centered $H$ minima.

The main feasible branch has first coefficient
\begin{equation}\label{eq:H-main}
 \kappa_2=B(a_*+T-\rho m_*).
\end{equation}
At $\eta=0$,
\[
 \kappa_2=-T-\tfrac14,\qquad \kappa_1=-T,\qquad
 \kappa_1-\kappa_2=\tfrac14,\qquad
 \kappa_0-\kappa_2=(12+7\rho)/4>0.
\]
Continuity preserves both strict gaps for fixed small positive
$\eta$. For this first-order separation an explicit sufficient
restriction is $0<\eta<1/100$. In fact, differentiating the displayed
parameter formulas and using $s_*=s_0+\eta\ge s_0$ gives
\[
 \begin{split}
 \kappa_1-\kappa_2&\ge\tfrac14-11\eta>0,\\
 \kappa_0-\kappa_2&\ge(12+7\rho)/4-9\eta>0.
 \end{split}
\]
The derivative bounds used here are
$|\partial_\eta(\kappa_1-\kappa_2)|\le5+33\rho/8<11$ and
$|\partial_\eta(\kappa_0-\kappa_2)|\le(19+11\rho)/4<9$.
This supplies no effective bound on $e$.
A sequence of minimizing centered polygons in either
other neighborhood would contradict Lemma~\ref{lem:competing-W}
after division by $e$. All centered minima therefore eventually lie
in the main neighborhood, where Lemma~\ref{lem:main-W} applies.
\end{proof}

\section{Scalar comparison and intrinsic sharpness}
\label{sec:sharpness}

For completeness the exact scalar kernel from~\eqref{eq:contact-family}
can be written using $\Pi=QS$, $r=A-D$ and $h_*=1-m_*e$ as
\begin{equation}\label{eq:kernel}
 F_e=Z+
 \frac{Z^2(h_*A^2+D^2)-Z(h_*A+D)
 +(A+D)Zr(D-h_*A)\Pi}
 {ADZ^2-(A+D)Z+1+r^2\Pi}.
\end{equation}
Its denominators stay separated from zero on a fixed collar. Both
branches in~\eqref{eq:two-branches} reduce to $G(Z)$ at $e=0$, and
have the same first coefficient
\begin{equation}\label{eq:shared-first}
 f_1(Z)=\frac{Z[(a_*+T)-m_*(Z-1)]}{(Z-1)^2}.
\end{equation}
Their scalar second derivatives are positive on a smaller collar
for small $e$, since $G''(T)=\rho>0$. Each has a unique interior
minimum with displacement $O_\eta(e)$ from $T$.

Writing the branches as $G+ef_1+e^2g_j+O_\eta(e^3)$, their separately
optimized minima are
\[
 C_*+ef_1(T)+e^2\left[g_j(T)-\frac{f_1'(T)^2}{2G''(T)}\right]
 +O_\eta(e^3).
\]
The common radial-optimization correction cancels. The product-width
difference at $T$ is $(\tau-2\eta)^2/4$, and direct expansion of
\eqref{eq:kernel} gives the difference coefficient
\begin{equation}\label{eq:c-eta}
 c_\eta=\left(1-\frac{2\eta}{\tau}\right)^2
              \frac{(s_0m_*)^2}{16\rho}>0.
\end{equation}
Using actual $W$ from Proposition~\ref{prop:global-W} and only the
feasible offcenter upper bound for $V$ therefore proves
\begin{equation}\label{eq:gap-lower}
 W(K_{e,\eta})-V(K_{e,\eta})
 \ge c_\eta e^2-O_\eta(e^3).
\end{equation}
No assertion that this offcenter branch is the actual unrestricted
minimum is needed.

\begin{lemma}\label{lem:lower-metric}
For each fixed sufficiently small $\eta>0$,
\begin{equation}\label{eq:lower-sandwich}
 H\subset M_eK_{e,\eta}\subset(1+e+G_0e^2)H,
 \qquad0<\delta(K_{e,\eta})\le e+G_0e^2.
\end{equation}
\end{lemma}
\begin{proof}
The inverse image $M_e^{-1}e_1$ lies exactly on $[e_1,-w_e]$ with
segment parameter $1/[\rho(1+e)]$, since $\rho G_0=2T$.
Also $M_e^{-1}e_2=e_2$ and $M_e^{-1}(1,1)=j_e$.
Symmetry and convexity prove the inner inclusion.

The potentially maximal outer strip values are
\begin{center}
\begin{tabular}{c|c}
point & maximal relevant $H$-strip value after $M_e$\\\hline
$e_1$ & $1+e$\\
$j_e,e_2$ & $1$\\
$v_e$ & $1+e-G_0a_*e^2$\\
$z_e$ & $1+(1-s_*\eta)e$\\
$w_e$ & $1+e+G_0e^2$
\end{tabular}
\end{center}
The other signed strips have fixed slack or a strictly smaller first
or second coefficient. This gives the outer inclusion. If the
distance were zero, bounded sandwich maps and bounded inverses
would have a convergent invertible subsequence taking this fixed
body exactly to $H$. An invertible linear map preserves the number
of extreme vertices, contradicting Lemma~\ref{lem:twelve-geometry}.
\end{proof}

Divide~\eqref{eq:gap-lower} by the \emph{upper} distance estimate
in~\eqref{eq:lower-sandwich}. For every fixed small $\eta>0$,
\[
 \liminf_{e\downarrow0}
 \frac{W(K_{e,\eta})-V(K_{e,\eta})}{\delta(K_{e,\eta})^2}
 \ge c_\eta.
\]
As $\eta\downarrow0$, $m_*\to T+1/s_0$ and
$c_\eta\to T^2/(16\rho)=C_{\mathrm{loc}}$.
For each neighborhood, first take $e$ small at a fixed $\eta$,
then take $\eta$ small. Equivalently choose a diagonal sequence.
This proves the lower half of Theorem~\ref{thm:sharp};
Proposition~\ref{prop:upper} proves the other half.

\section{Verification of the displayed calculations}
\label{sec:verification}

The proof above is analytic. Exact symbolic calculations check the
contact-system expansion~\eqref{eq:first-vector}--\eqref{eq:second-vector},
its complete radial-contrast cancellation, the metric factorizations,
and the sharpness coefficient. Finite geometric checks supplement the
turn, support, containment, gauge-selection, and sandwich identities.
The Verification and Reproducibility Report specifies each route,
its input/output identities, controls, and limits. Successful finite
checks alone do not establish the compactness, convex-duality,
uniform-remainder, or global centered-minimum arguments.

For interpreting truncated geometric checks, the zero predicates have
an exact incidence meaning. At each of the two checked $\eta$ values,
the thirty predicates zero through degree two comprise twelve facet
endpoint incidences, eight enclosure anchor incidences, four selected-
form self-comparisons, five inner-sandwich incidences, and the exact
maximal outer strip. The formulas above supply their exact identities;
a zero jet by itself is not a positive-parameter sign certificate.
The other checked predicates have a positive leading coefficient.
Independent exact positive-parameter calculations provide a separate
finite implementation check, with no claim to exhaust the continuous
parameter domain.

The strict offcenter auxiliary-point test is a useful falsification
control: replacing $Q=1+\eta$ by $Q=1$ produces the negative
residual stated after Lemma~\ref{lem:feasible-comparisons}.
Historical checker references are not used as proof. The current
support contains the operative exact sources and reproduction route;
the report distinguishes re-executed checks from retained historical
records.

\section{Scope, further extensions, and assurance}\label{sec:assurance}

\paragraph{Scope and further directions.}
The sharp coefficient concerns the untranslated linear Banach--Mazur
distance and all origin-symmetric planar convex bodies with interior.
For every positive error in the coefficient there is a common sufficiently
small neighborhood; the assertion is not an exact finite-radius inequality
with the limiting coefficient and zero remainder. The twelve-gon sharpness
construction uses a fixed auxiliary parameter before the small deformation
tends to zero, followed by a second limit. No uniform effective cutoff in
both parameters, exact unrestricted minimum for those twelve-gons, minimal
vertex count or complete classification of extremizing sequences is claimed.
Rigidity of extremizing profiles and effective neighborhoods remain natural
further questions.

\paragraph{Research standard, status and proof coverage.}
The author uses the AI Assisted Mathematical Research Public Release Standard
(AIM-R), the author's own published research and verification protocol,
version~2.6, editorial edition~2~\cite{Standard}, and its organization and
readability companion~\cite{Readability}. The principal result retains
provisional candidate status conditional on the two stated hexagon premises.
The proof supplies the actual-minimum localization, convex dual certificate,
uniform comparison, actual metric inequalities and global centered-minimum
argument. Finite programs check specified identities and configurations;
they do not mechanically establish these continuous implications or
re-certify the imported results. The accompanying Public Research Assurance
Record maps the theorem to its evidence and remaining assurance. This
protocol is not external accreditation or certification.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted substantively with proof development, exact calculation,
checking and exposition. ChatGPT (OpenAI) provided adversarial AI component
review of the precursor proof; the report records its actual scope and the
integrated corrections. Claude (Anthropic) provided adversarial AI review of
the manuscript and a scoped follow-up that reconstructed the expanded
arguments identified by the initial exposition assessment.
Robert Barritz directed the work, commissioned
checks and review, and retains release and correction responsibility.
No qualified human mathematical examination or formal proof verification
of this result is documented. The report records the exact review coverage,
context disclosures and checked finding dispositions.

\paragraph{Tools and computational resources.}
Python and SymPy check exact symbolic identities and truncated coefficient
predicates. A separately written reviewer program uses rational-pair
arithmetic in $\mathbb Q(\sqrt2)$ on actual positive-parameter configurations.
These are supplementary finite checks, not certified global optimization or
formal verification. Their reproduction needs local Python packages but
no solver, accelerator, network access or external AI service. Exact versions,
commands, execution scope and material limitations are in the report.

\paragraph{Supporting material and reproducibility.}
The article and sources are accompanied by
\begin{quote}\footnotesize
\nolinkurl{PLANAR_SHARP_ALL_BODY_SUPPORT_V1_20261106.zip}\\
\nolinkurl{report/PLANAR_SHARP_ALL_BODY_VERIFICATION_REPORT_V1_20261106.pdf}.
\end{quote}
The support's \texttt{README.md}, \texttt{verify\_support.py} and
\texttt{REPRODUCE.md} distinguish argument inspection, file integrity,
finite mathematical replay and rebuilding the PDFs. They identify the exact
source premises, review, code, expected outputs and evidence scope.
Checksums identify files; they do not establish correctness.

\paragraph{Reuse and corrections.}
Original text, code and data are offered under CC0~1.0 Universal. Included
software and cited materials retain their applicable rights and notices.
Reports may be submitted at \url{https://tally.so/r/XxVr7O}, identifying
the edition and affected statement. Robert Barritz retains correction
responsibility. Released editions will be preserved, with substantive
corrections linked to the versions they affect under the response process
recorded in the support.

\end{document}